\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=30mm,right=30mm,headheight=22pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered,hypertexnames=false]{hyperref}
\definecolor{ink}{HTML}{182F45}
\definecolor{link}{HTML}{00635C}
\definecolor{linegray}{HTML}{9DAFBB}
\hypersetup{pdftitle={The Independence of Erd\H{o}s's Complement Conjecture for Connected Sets},
pdfauthor={Justin Du},pdfsubject={General topology and set theory},
pdfkeywords={connected subspaces, biconnected sets, dominating number, random reals},
colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfdisplaydoctitle=true}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linegray}\leaders\hrule height 0.35pt\hfill}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\cont}{\mathfrak c}
\newcommand{\dom}{\mathfrak d}
\newcommand{\bnd}{\mathfrak b}
\newcommand{\N}{\omega}
\newcommand{\B}{\omega^\omega}
\newcommand{\cl}[2]{\operatorname{cl}_{#1}#2}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\sm}{\setminus}
\newcommand{\om}{\varnothing}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The Independence of Erd\H{o}s's Complement\\[4pt]
Conjecture for Connected Sets\par}
\vspace{10pt}
{\large Justin Du\par}
\vspace{5pt}
{\small December 2026\par}
\end{center}
\begin{abstract}
In 1944 Erd\H{o}s conjectured that every nondegenerate connected
Euclidean set contains a nondegenerate connected subset omitting
continuum many points. Under the continuum hypothesis, M.~E.~Rudin
constructed a planar example in which every such complement is
countable. We prove the conjecture for all separable metric spaces
when the dominating number is smaller than the cofinality of the
continuum. This gives independence from ZFC, relative to its
consistency, already for subsets of the plane. The main topological
step is a ZFC covering theorem. In a nondegenerate connected separable metric
space in which any two nondegenerate connected subsets intersect,
we cover a nonempty open set, apart from a prescribed countable dense
set, by at most $\mathfrak d$ closed sets with dense connected
complements. In the random real model one of these closed sets
has size continuum, and deleting any subset of it preserves
connectedness.
\end{abstract}


\section{The question and the main results}\label{sec:intro}

A space is \emph{nondegenerate} if it has at least two points.
Write $\cont=2^{\aleph_0}$. In \emph{Some remarks on connected sets},
Erd\H{o}s \cite[p.~443]{Erdos} asked how many points of
a connected set one can omit while retaining a nondegenerate
connected subset. He reported an argument of Arthur Stone for
an infinite complement and proposed the following strengthening,
stated here for Euclidean sets.

\medskip
\noindent\textbf{Complement conjecture.}
For every nondegenerate connected $X\subseteq\R^n$ there is a
nondegenerate connected $Y\subseteq X$ such that
\begin{equation}\label{eq:goal}
                         |X\sm Y|=\cont .
\end{equation}

No closedness, measurability or definability is assumed of either
set. The question on p.~445 of the same paper asks for a change
of homeomorphism type. The two questions concern different properties
of the inclusion $Y\subseteq X$.

Let $\dom$ be the least size of a family in $\B$ that dominates
every function in $\B$ under eventual domination. Here
$\N=\{0,1,\ldots\}$, and $\cf$ denotes cardinal cofinality.

\begin{theorem}\label{th:main}
Assume $\dom<\cf(\cont)$. Every nondegenerate connected separable
metric space $X$ contains a nondegenerate connected subspace $Y$
satisfying \eqref{eq:goal}.
\end{theorem}

\begin{corollary}\label{th:indep}
If ZFC is consistent, the complement conjecture is independent of
ZFC. This holds for each fixed ambient dimension $n\ge2$, as well
as for the assertion quantified over all finite dimensions and its
extension to all separable metric spaces.
\end{corollary}

Rudin \cite[p.~15]{Rudin} proved under the continuum hypothesis (CH) that there is a nondegenerate
connected $M\subseteq\R^2$ such that $M\sm N$ is at most countable
for every nondegenerate connected $N\subseteq M$. She explicitly
identified p.~443 of \cite{Erdos} as the source of the conjecture.
For the other direction we use Theorem~\ref{th:main} in a random
real extension. The model calculation is given in
Section~\ref{sec:models}. In dimension one the assertion follows in
ZFC by taking a nondegenerate closed subinterval in the interior
of the given interval.

\subsection{A covering theorem in ZFC}

Every nonempty open subset of a nondegenerate connected separable
metric space has size $\cont$. Indeed, a sufficiently small open ball
in that subset realizes a nontrivial interval of distances from its
centre. For the upper bound, the distances to a countable dense set
determine a point.

As Erd\H{o}s observed, a counterexample must be widely connected,
meaning that every nondegenerate connected subset is dense. Otherwise
its complement contains a nonempty open set. A counterexample must
also satisfy
\begin{equation}\tag{I}\label{eq:I}
\begin{gathered}
 \text{any two nondegenerate connected subspaces of }X
 \text{ intersect}.
\end{gathered}
\end{equation}
Indeed, if two such subspaces are disjoint, either one omits all
the points of the other. We use \emph{biconnected} in the sense of
\eqref{eq:I} for a nondegenerate connected space.

Call a closed subset $D$ of $X$ \emph{removable} if $X\sm D$ is dense
and connected. Then $D$ is nowhere dense, and $X\sm E$ is dense
and connected for every $E\subseteq D$. This follows from the
elementary fact that every space between a connected set and its
closure is connected.

\begin{theorem}[Covering theorem]\label{th:cover}
Let $X$ be a biconnected separable metric space and $S$ a countable
dense subset. There are a nonempty open $U\subseteq X$ and closed
removable sets $D_{j,f}$, for $j\in\N$ and $f\in\B$, such that
\begin{align}
 U\sm S&=\bigcup_{j\in\N}\ \bigcup_{f\in\B}D_{j,f},\label{eq:cover}\\
 f\le g&\quad\Longrightarrow\quad D_{j,f}\subseteq D_{j,g}
 \qquad(j\in\N).\label{eq:inc}
\end{align}
Here $\le$ is the pointwise order. Consequently $U\sm S$
has a cover by at most $\dom$ closed removable sets.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{th:main}]
We may assume \eqref{eq:I}. Close a dominating family of
size $\dom$ under finite modifications. It still has size $\dom$
and is cofinal for the pointwise order. By \eqref{eq:inc} we may
restrict \eqref{eq:cover} to this family. Since $|U\sm S|=\cont$
and $\dom<\cf(\cont)$, some $D_{j,f}$ has size $\cont$. Its complement
contains $S$, so is nondegenerate, and it is connected by construction.
\end{proof}

The proof of Theorem~\ref{th:cover} uses two ways of preserving
connectedness. We first split a totally disconnected subspace while
protecting finitely many points at a time. We then use compact connected
subsets of $\beta X$ to rule out separations after deletion.
Parts of the splitting argument appear in \cite[Section~14]{Du}
in the study of the homeomorphism question. Here we organize the
deletions into increasing families and obtain the covering in ZFC.
We include the full argument.

\section{Splitting a totally disconnected subspace}\label{sec:split}

We use a binary tree of relatively clopen splittings. The argument
along a single branch is the component construction of Lipham
\cite[Lemma~1]{Lipham}. We will need to remove finitely many nodes
from different branches simultaneously. All closures below are taken
in the space indicated by the subscript.

\begin{lemma}\label{lem:split}
Suppose $Z$ is connected, $A\subseteq Z$ is nonempty and connected,
and $F=Z\sm A$ is second countable and totally disconnected.
For every finite $E\subseteq F$ there is an increasing sequence
$(B_m)_{m\in\N}$ of sets closed in $F$ such that
\[
      \bigcup_m B_m=F\sm E,\qquad
      Z\sm B_m\ \text{is connected for every }m.
\]
Neither closedness of $A$ nor second countability of $Z$ is required.
\end{lemma}

\begin{proof}
We may assume $F\ne\om$. Start with the root $F$. Whenever a node
$G$ has at least two points, it is disconnected, so split it into
two nonempty disjoint relatively clopen children $G_0,G_1$. Stop at
singletons. At each countable limit ordinal take the nonempty
intersections along branches reaching that level. All nodes are
closed in $F$, by induction.

For a fixed $x\in F$ there is a unique branch through $x$. At each
split along this branch a member of a fixed countable base of $F$
meets the parent and misses the child containing $x$, since this
child is closed in $F$. That member cannot be used at any later
split on the branch. Thus a branch through a point cannot split at
every countable ordinal. It reaches $\{x\}$ at some countable stage.

\smallskip
\noindent\emph{Single nodes.}
The complement of the root in $Z$ is $A$. At a limit the complement
of an intersection is an increasing union of connected complements
containing $A$. For the successor step let $Z\sm G$ be connected.
Suppose that $Z\sm G_0$ is disconnected. Some nonempty clopen part
$D$ of a separation misses $Z\sm G$, so $D\subseteq G_1$.
The two children are separated in $Z$, in the precise sense that
\begin{equation}\label{eq:sep}
           G_i\cap\cl{Z}{G_{1-i}}=\om\qquad(i=0,1).
\end{equation}
Consequently no point of $D$ is a limit of $G_0$, and no point
of $G_0$ is a limit of $D$. The relative openness and closedness
of $D$ in $Z\sm G_0$ therefore hold in $Z$ as well. This contradicts
connectedness. Interchanging the children proves the other case.

\smallskip
\noindent\emph{Finite unions.}
We prove by induction on the size of a finite family of nodes that
its union has connected complement in $Z$. The empty family and
the single-node case are settled. Discard any node contained in
another selected node. If at least two remain, they are incomparable.
At their first split they lie in the two children of a common node
$G$, with at least one selected node in each child. Such a split
exists because a limit level only takes intersections. Write $B_i$
for the union of the selected nodes in $G_i$.

If $Z\sm(B_0\cup B_1)$ had a separation, take a nonempty clopen
side $D$ missing the connected set $Z\sm G$. Then $D\subseteq G$.
Choose $i$ with $D_i=D\cap G_i\ne\om$. This set is clopen in $D$
and hence in $Z\sm(B_0\cup B_1)$. By \eqref{eq:sep} it remains
clopen on adjoining $B_{1-i}$, so it is clopen in $Z\sm B_i$.
It misses $A$, contradicting the induction hypothesis for the
smaller family defining $B_i$.

\smallskip
\noindent\emph{Avoiding a finite set.}
If $E=\om$ take $B_m=F$. Otherwise, for each $x\in F\sm E$ take
the first node along its branch missing $E$. There is such a node
because the branch ends at $\{x\}$. It cannot first occur at a limit,
since a decreasing family of nonempty subsets of a finite set has
nonempty intersection. Its parent lies on the branch of some
$e\in E$. There are only finitely many such branches and each is
countable, so the nodes just chosen form a countable cover of
$F\sm E$. Exhaust this cover by finite subfamilies, allowing the
empty family and repetitions when needed. Their increasing unions
$B_m$ have the asserted properties.
\end{proof}

\begin{lemma}\label{lem:protect}
With $Z,A,F$ as in Lemma~\ref{lem:split}, let $S$ be a countable
dense subset of $Z$. There are sets $B_f$ closed in $F$, indexed
by $f\in\B$, increasing under pointwise comparison, such that
\[
          F\sm S=\bigcup_{f\in\B}B_f,\qquad
          Z\sm B_f\ \text{is dense and connected}.
\]
\end{lemma}

\begin{proof}
Write $S=\{s_0,s_1,\ldots\}$, with repetitions if necessary.
For each $n$ apply Lemma~\ref{lem:split} to
$E_n=F\cap\{s_0,\ldots,s_n\}$, and denote the resulting sequence
by $(B_{n,m})_m$. Put
\[
              B_f=\bigcap_{n\in\N}B_{n,f(n)} .
\]
Every $x\in F\sm S$ belongs to $B_f$ for a suitable $f$, by choosing
one index in each row. Conversely $B_f$ misses all of $S$.
Its complement is the union of the connected spaces
$Z\sm B_{n,f(n)}$. They share $A$ and collectively contain $S$.
Closedness in $F$ and monotonicity follow from the corresponding
properties in each row.
\end{proof}

If $H$ is closed in a subspace $X$ of $Z$ and $H\subseteq F\cap X$,
then $H\cap B_f$ is closed in $X$. Moreover,
$Z\sm(H\cap B_f)$ is still dense and connected because it contains
$Z\sm B_f$. In the next section it will be important to justify
connectedness after passing from $Z$ back to $X$.

\section{Connected compact sets and the covering theorem}\label{sec:beta}

Let $X$ be a nondegenerate connected separable metric space. Write
$K=\beta X$ for its Stone--\v{C}ech compactification. Thus $X$ is
dense in the compact Hausdorff space $K$, and every continuous map
from $X$ to $[0,1]$ extends to $K$. For these properties one can
simply take the closure of the evaluation embedding of $X$ into
the cube indexed by all continuous $[0,1]$-valued functions on $X$.
The space $K$ is connected by density of $X$. A subcontinuum here
is a nonempty compact connected subspace, possibly a singleton.
There is no metrizability assumption on $K$.

\begin{lemma}[Local extension]\label{lem:local}
Let $D\subseteq X$, and let $T$ be a subcontinuum of $K$ disjoint
from $\cl K D$. Every continuous $c:X\sm D\to\{0,1\}$ agrees on
$X\cap G$ with a continuous binary function on some open neighbourhood
$G$ of $T$ in $K$ disjoint from $\cl K D$. In particular, if
$(X\cup T)\sm D$ is connected, so is $X\sm D$.
\end{lemma}

\begin{proof}
By normality choose $G$ with
$T\subseteq G\subseteq\cl K G\subseteq K\sm\cl K D$.
The restriction of $c$ to $X\cap\cl K G$ is defined on a closed
subset of $X$. Extend it to a continuous $[0,1]$-valued function
on $X$ by the Tietze extension theorem, and then to a continuous
$h:K\to[0,1]$. On $G$ it is binary since $G\cap X$ is dense there.

Put $L=(X\cup T)\sm D$. The open sets $G\cap L$ and $L\sm T$
cover $L$. Use $h$ on the first and $c$ on the second. They agree
on the overlap, and $h$ agrees with $c$ also on $X\cap T$.
Thus a nonconstant $c$ would extend to a nonconstant continuous
binary function on $L$.
\end{proof}

The next lemma uses only a countable base of $X$. It allows compact
connected sets to test for separations even when their traces on $X$
are empty.

\begin{lemma}\label{lem:tests}
There is a sequence of proper subcontinua $(T_n)_{n\in\N}$ of $K$
such that for every $D\subseteq X$,
\begin{equation}\label{eq:test}
  \cl K D\cap T_n=\om\quad\text{for all } n
   \quad\Longrightarrow\quad X\sm D\text{ is connected}.
\end{equation}
Any prescribed countable set of points of $X$ may be included
among the $T_n$ as singleton terms.
\end{lemma}

\begin{proof}
Take a countable base of nonempty open sets in $X$. For every
disjoint pair $U,V$ of these sets choose open representatives
$\widehat U,\widehat V$ in $K$ with traces $U,V$.
The representatives are disjoint by density.

We recall why components in a compact Hausdorff space are
intersections of clopen neighbourhoods. Let $Q$ be the intersection
of all clopen neighbourhoods of a point $p$. If $Q$ were separated,
its two compact parts would have disjoint open neighbourhoods.
By compactness a finite intersection of the clopen neighbourhoods
of $p$ would lie in their union. Cutting that intersection by the
open neighbourhood containing $p$ gives a clopen neighbourhood of
$p$ missing part of $Q$, a contradiction. Thus $Q$ is connected,
and equality with the component follows.

There is a proper subcontinuum meeting both representatives.
Choose $x\in\widehat U$ and a nonempty open $W$ in $K$ with
$\cl K W\subseteq\widehat V$. The component of $x$ in $K\sm W$
meets the boundary of $W$. If it missed that compact
boundary, the preceding fact and compactness would give a clopen
neighbourhood of $x$ in $K\sm W$ missing the boundary. This set
would be closed in $K$ and open in $K$ since it lies in the
interior of $K\sm W$. It would separate $K$. Thus the component is a suitable subcontinuum.

Enumerate the chosen subcontinua and the requested singletons.
If the premise of \eqref{eq:test} holds but a nonconstant continuous
binary colouring of $X\sm D$ exists, choose disjoint basic $U,V$ whose
traces there are nonempty and coloured $0,1$, respectively. Use
Lemma~\ref{lem:local} at their selected $T_n$. The extension is zero
on $G\cap\widehat U$ and one on $G\cap\widehat V$, since the traces
on $X$ are dense in those open sets. Both meet $T_n\subset G$.
This contradicts connectedness of $T_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cover}]
Use Lemma~\ref{lem:tests} with the given dense set $S$. The following
two cases depend only on the traces of this sequence of subcontinua.

\smallskip
\noindent\emph{Case 1. Some $F=X\sm T_n$ is totally disconnected.}
Put $T=T_n$, $U=F$, $Z=X\cup T$ and $A=T$. Then $U$ is nonempty
and open in $X$, since $T$ is closed and proper in $K$.
The space $Z$ is connected, $S$ is dense in $Z$, and $Z\sm A=F$
is second countable. Obtain $(B_f)$ from Lemma~\ref{lem:protect}.

Cover $F$ by countably many sets $H_j$ closed in $X$ such that
$\cl K {H_j}\cap T=\om$. For each $x\in F$ choose a $K$-open
neighbourhood whose closure misses $T$. Use the Lindel\"of property
of $F$ to select countably many of their traces covering $F$, and
take the closures of those traces in $X$. Set
\[
                       D_{j,f}=H_j\cap B_f .
\]
These sets are closed in $X$, increase with $f$, and cover exactly
$U\sm S$. Each $Z\sm D_{j,f}$ is connected by the observation after
Lemma~\ref{lem:protect}. Its trace $X\sm D_{j,f}$ is connected by
Lemma~\ref{lem:local}, because $\cl K{D_{j,f}}$ misses $T$. It contains
$S$, as required.

\smallskip
\noindent\emph{Case 2. Every $X\sm T_n$ contains a nondegenerate
connected set $A_n$.}
We will take $U=X$. Put $H_n=X\cap T_n$. By \eqref{eq:I} the space
$F_n=X\sm A_n$ is totally disconnected. Apply
Lemma~\ref{lem:protect} in $Z=X$ with $A=A_n$, writing $B_{n,f}$
for the resulting sets. Since $H_n$ is closed in $X$ and contained
in $F_n$, the sets
\[
                        D_{n+1,f}=H_n\cap B_{n,f}
\]
are closed and removable in $X$ and cover $H_n\sm S$ for fixed $n$.
This accounts for all points on the chosen subcontinua except $S$.

For the remaining points choose, for each $n$, decreasing open
neighbourhoods $O_{n,m}$ of $T_n$ in $K$ such that
\begin{equation}\label{eq:trace}
                X\cap\bigcap_m O_{n,m}=H_n .
\end{equation}
Only equality on $X$ is needed. As in Case~1, cover $X\sm T_n$
by countably many traces of $K$-open sets with closures disjoint
from $T_n$. Take $O_{n,m}$ to be the complement in $K$ of the
union of the first $m+1$ of these closures. Finite covers can
be repeated. Define
\[
       D_{0,f}=X\sm\bigcup_{n\in\N}O_{n,f(n)} .
\]
This is closed in $X$ and increases with $f$. Its closure in $K$
misses every $T_n$, since the open neighbourhood $O_{n,f(n)}$
misses $D_{0,f}$. Hence $X\sm D_{0,f}$ is connected by
Lemma~\ref{lem:tests}. It contains $S$ by the singleton terms.
For $x\in X\sm\bigcup_n H_n$ use \eqref{eq:trace} to choose $f(n)$
so that $x\notin O_{n,f(n)}$ for each $n$. This places $x$ in
$D_{0,f}$ and finishes the covering.
\end{proof}

\section{Cardinal consequences and the two models}\label{sec:models}

We record the size estimates separately to clarify the role of
cofinality. Write $f\leq^* g$ if $f(n)\le g(n)$ for all but finitely
many $n$. The bounding number $\bnd$ is the smallest size of a
subset of $\B$ with no common $\leq^*$-upper bound.

\begin{proposition}\label{prop:lambda}
Let $\lambda\le\cont$ have uncountable cofinality. Suppose
\[
              \lambda<\bnd
              \qquad\text{or}\qquad
              \dom<\cf(\lambda).
\]
Every biconnected separable metric space $X$ has a closed removable
set $D$ of size at least $\lambda$. More precisely, for $U,S$ as in
Theorem~\ref{th:cover}, each $P\subseteq U\sm S$ of size $\lambda$
has $\lambda$ points in one such $D$.
\end{proposition}

\begin{proof}
For each $p\in P$ choose $j_p,f_p$ with $p\in D_{j_p,f_p}$.
Fix $j_p=j$ on a subfamily of size $\lambda$, using
$\cf(\lambda)>\aleph_0$. If $\lambda<\bnd$, one function eventually
dominates all the remaining $f_p$. Its countably many finite
modifications supply pointwise upper bounds for the individual $f_p$.
If $\dom<\cf(\lambda)$, use all finite modifications of a dominating
family instead. In either case fewer than $\cf(\lambda)$ functions
suffice. One of them, say $g$, bounds $\lambda$ of the $f_p$
pointwise. Then $D_{j,g}$ contains the corresponding points.
\end{proof}

\begin{corollary}\label{cor:wide}
Under the hypotheses on $\lambda$ in Proposition~\ref{prop:lambda},
every nondegenerate widely connected separable metric space $X$
contains a set $P$ of size $\lambda$ such that $X\sm E$ is dense
and connected for all $E\subseteq P$.
\end{corollary}

\begin{proof}
If \eqref{eq:I} holds, take any $\lambda$ points of the closed set
given by Proposition~\ref{prop:lambda}. Otherwise take disjoint
nondegenerate connected subsets $A,B$ of $X$. Any $\lambda$ points
of $A$ will do, since $B$ is dense and connected.
\end{proof}

In particular, when $\dom<\cf(\cont)$ there are $2^\cont$ distinct
nondegenerate connected subspaces of any such widely connected $X$,
obtained by varying $E$. They realize $2^\cont$ homeomorphism types.
Indeed, for each fixed type its copies in $X$ are images of continuous
maps from one separable representative to $X$. Each map is determined
by countably many values, giving at most $\cont^{\aleph_0}=\cont$
copies per type.

\begin{corollary}\label{cor:rudin}
If a nondegenerate connected separable metric space $M$ has the
property that $M\sm N$ is countable for every nondegenerate connected
$N\subseteq M$, then
\[
                      \bnd=\aleph_1,\qquad \dom=\cont .
\]
\end{corollary}

\begin{proof}
Such a space is biconnected by the cardinality observation in
Section~\ref{sec:intro}. Every closed removable set is countable.
Applying Proposition~\ref{prop:lambda} with $\lambda=\aleph_1$
rules out $\bnd>\aleph_1$. Conversely any countable family $(f_i)$
is eventually bounded by $n\mapsto\max_{i\le n} f_i(n)$. For the
second assertion the cover by $\dom$ sets in Theorem~\ref{th:cover}
gives $\cont\le\dom\cdot\aleph_0=\dom$, and $\dom\le\cont$.
\end{proof}

The bounding-number conclusion also follows from the connected
partition argument in \cite[Proposition~14.4]{Du}. Here the same
covering theorem gives both equalities. For the original complement
conjecture it is essential to obtain a complement of size $\cont$.
Merely excluding countable complements leaves open the possibility
of intermediate cardinalities.

\subsection{Relative consistency}

\begin{proof}[Proof of Corollary~\ref{th:indep}]
We recall the random real calculation to specify exactly which
cardinals occur. We use the usual relative consistency of GCH
via the constructible universe and the forcing theorem, including
cardinal preservation by ccc forcing \cite{Jech}. For the random
algebra see also \cite[Propositions~7.7--7.9]{PBN}.

\smallskip
\noindent\emph{Failure.}
In a model of CH, Rudin's theorem \cite{Rudin} gives a planar
counterexample with countable complements. Embedding the plane as a
coordinate plane gives the same conclusion in every $\R^n$, $n\ge2$.

\smallskip
\noindent\emph{Validity.}
Start with GCH and put $\kappa=\aleph_2$. Use the probability algebra
of $2^{\kappa\times\N}$ with independent fair bits, taking the product
$\sigma$-algebra modulo null sets. Force with its nonzero elements.
This algebra is complete. Indeed, for any family one can choose
a sequence of finite unions with measures tending to the supremum
of the measures of finite unions. Their countable union is a least
upper bound modulo null sets. Any antichain of positive elements
is countable, by grouping the elements according to a positive
lower bound on their measures. Thus cardinals and cofinalities
are preserved.

The $\kappa$ coordinate reals are pairwise distinct in the extension,
since the event of equality of a fixed pair is null. Every product
measurable set depends on at most countably many coordinates, with
a Borel code on that countable product. In the ground model
$\kappa^{\aleph_0}=\kappa$ by GCH, so the algebra has size at most
$\kappa$. A name for a real can be represented by a sequence of Boolean
values, one for each bit. Hence there are at most $\kappa$ reals
in the extension and $\cont=\aleph_2$ there.

For a name $\dot f$ forced to be in $\B$, choose in the ground model
a function $g$ so that
\[
  \mu\bigl(\lVert\dot f(n)>g(n)\rVert\bigr)<2^{-n-1}
   \qquad(n\in\N),
\]
where $\mu$ is the probability measure and the double bars denote
Boolean truth values. This is possible since the Boolean values
of $\dot f(n)=k$ form a countable partition of unity as $k$ varies.
The measure of the union of the exceptional events for $n\ge m$
is at most $2^{-m}$. Their limsup is therefore null, so the forcing
ensures $\dot f\leq^*g$. The ground-model functions, of cardinality
$\aleph_1$, remain a dominating family. No countable family dominates,
as seen by adding one to the diagonal bound used above. Thus
\[
            \dom=\aleph_1<\aleph_2=\cf(\cont)=\cont .
\]
Theorem~\ref{th:main} now applies to all nondegenerate connected separable
metric spaces in the extension, including spaces first appearing there.
This proves both relative consistency assertions.
\end{proof}

\paragraph{Scope.}
The argument gives a sufficient condition for the complement
conjecture and necessary conditions for the countable-complement
property. The estimate on the size of one member of the cover
uses $\dom<\cf(\cont)$. At a singular continuum the weaker
inequality $\dom<\cont$ alone would not justify that counting step.

\paragraph{Computational assistance.}
OpenAI Codex assisted with the investigation and proof development,
including the organization of the deletion argument, and drafted
the manuscript. The results here are given by mathematical proofs.
No machine verification or independent peer review is claimed.

\end{document}